\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Reconfiguring gracefully labeled trees\\with a unit-edge exchange}
\author{Akram Younso\\ \small Project director and contact person, Aky-lab\\
\small\href{mailto:AkramYounso@protonmail.com}{\texttt{AkramYounso@protonmail.com}}}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
On the vertex set $\{0,\ldots,m\}$ consider trees with one edge of
each length from $1$ to $m$. We prove that all such trees are connected
by exchanges which may change the unit edge and at most one other
edge. More generally, every acyclic choice of the longest edges extends
to a tree, and all its completions are connected while those edges stay
fixed. We give a sufficient condition for the same conclusion with general ordered colors. The proof constructs common shorter edges for two different
choices at the first length of disagreement. A seven-vertex example
requires a simultaneous exchange when the longer edges are fixed.
For a prescribed target shape we exhibit a seven-vertex obstruction
to transporting individual edge lengths in one bridge replacement.
An exhaustive search through ten vertices succeeds when only the
bridge length and the sets of lengths on its two sides are prescribed.
\end{abstract}

\section{The reconfiguration theorem}
Write $V_m=\{0,\ldots,m\}$ and give the edge $xy$ of the complete
graph on $V_m$ length $|x-y|$. A \emph{state} is a spanning tree
with one edge of each length $1,\ldots,m$. Thus vertex labels are
fixed and different edge sets are distinguished, even when the trees
are isomorphic. Write $T_s$ for the edge of length $s$ in a state $T$.
Join distinct states $T,T'$ by a move when $T_s=T'_s$ for all but at
most one $s\ge2$. The unit edge may change in the same move. A
simultaneous replacement is a single step whose two endpoints are states.

\begin{theorem}\label{thm:main}
Fix $0\le d\le m$. Prescribe one edge of each length $d+1,\ldots,m$,
and suppose these edges form a forest. There exists a state containing
them. Any two such states are joined by a sequence of moves throughout
which every prescribed edge stays fixed.
\end{theorem}

The empty prescription gives connectivity on all states. For instance
the alternating sequence $0,m,1,m-1,2,m-2,\ldots$, stopped once every
rank occurs, gives a path with successive lengths $m,m-1,\ldots,1$.
The theorem takes this single path to every state. Reaching a specified
abstract tree shape still requires that the shape admit a graceful
labeling.

\paragraph{Related work.}
Li studies the same difference-colored spanning trees by counting them
via rainbow maps and by removing cycles from such maps \cite{li}.
Jamison and Kinnersley prove connectivity to a star for rainbow trees
on a non-Boolean finite abelian group \cite[Sec.~4]{jk}. Their edge
color is the group sum of the endpoints, and a pivot introduces a
currently unused color. Here every available length occurs in every
state. Maezawa reports joint work with Yamaguchi on connectivity by
single flips for edge-colored host graphs \cite{my}. Our move reserves
one specified length for a second exchange, and our assertion applies
after fixing any feasible suffix of lengths.

\newpage
\section{Completion by decreasing length}
At length $s$, the candidate edges are $(i,i+s)$ for
$0\le i\le m-s$. Their connected components are the $s$ residue
classes modulo $s$, each traversed in increasing order. In particular,
if a graph $U$ on $V_m$ has no candidate of length $s$ between
distinct components, each residue class lies in a single component of
$U$. We use this observation twice.

\begin{lemma}\label{lem:extend}
Every acyclic prescription in Theorem~\ref{thm:main} has a completion.
\end{lemma}
\begin{proof}
Choose the remaining edges in decreasing order. Before length $s$,
the forest has $m-s$ edges and hence $s+1$ components, including
isolated vertices. The $s$ residue classes cannot cover those components
while each stays inside one. Add a length-$s$ edge between two
components. After length one we have a spanning tree.
\end{proof}

\begin{lemma}\label{lem:common}
Suppose $2\le d\le m$. Fix an acyclic prescription above $d$, and
let $e,f$ be distinct edges of length $d$ each individually extending
the prescription to a forest. The two forests have completions agreeing
at every length $2,\ldots,d-1$.
\end{lemma}
\begin{proof}
Work down from $s=d-1$ to $2$. The two partial forests agree at every
length greater than $s$ except $d$. Their union $U$ therefore has
$m-s+1$ edges. To keep both choices acyclic, it suffices to find one
length-$s$ edge joining distinct components of $U$.

Suppose none exists. Each residue class modulo $s$ lies inside one
component. Moreover $U$ contains an edge of length $s+1$; its
endpoints have different residues since $s\ge2$. Hence $U$ has at most
$s-1$ components. A graph on $m+1$ vertices with that few components
has at least $(m+1)-(s-1)=m-s+2$ edges, a contradiction. Add the same
edge to both forests and continue.

Each forest now has $m-1$ edges and two components. Some edge of the
unit path $0,1,\ldots,m$ crosses its component cut. Complete each
forest with any such edge. These last two choices may differ.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:extend} gives existence. For connectivity induct on
$d$. For $d=0$ there is only one completion; for $d=1$ any two
distinct completions differ only at the unit edge. If two states agree
at length $d\ge2$, fix that edge too and apply induction. Otherwise
apply Lemma~\ref{lem:common} to their two length-$d$ choices.
The resulting completions are adjacent, since only length $d$ and
possibly length one differ. Within each choice, induction connects the
original state to its corresponding completion while keeping all lengths
at least $d$ fixed. Concatenating the two paths with the intervening
move gives the required sequence.
\end{proof}

\newpage
\section{Why allow the unit edge to change?}
On $V_6$ prescribe the following four edges:
\[
 \begin{array}{c|rrrr}
  \text{length}&6&5&4&3\\ \hline
  \text{endpoints}&(0,6)&(0,5)&(2,6)&(3,6)
 \end{array}
\]
The components are $A=\{0,2,3,5,6\}$ and the singletons $\{1\}$ and
$\{4\}$. Neither remaining length, one or two, can join the two
singletons. Consequently a completion uses one length to join $1$ to
$A$ and the other to join $4$ to $A$. A move changing only one edge
must preserve this assignment: the singleton served by the unchanged
edge already has its connection, and the other still needs its own.
Both assignments occur:
\[
 \begin{array}{c|cc}
   &\text{unit edge}&\text{length-two edge}\\ \hline
   T &(0,1)&(2,4)\\
   T'&(3,4)&(1,3)
 \end{array}
\]
Thus the single-exchange graph for this prescription is disconnected,
although $T$ and $T'$ are one simultaneous move apart. The example
does not decide single-exchange connectivity when every length is free.

\paragraph{Constructive check.}
The accompanying Python verifier lists each choice of one edge per
length and retains the connected choices. For each resulting target
it runs the proof from the star centered at zero, using the largest
length of disagreement for $d$ and choosing the first available edge
in increasing order of its smaller endpoint. It checks every output
state and move, including preservation of the shared longest edges.
On $V_8$ it reaches all $4{,}020$ states in a total of $26{,}286$
moves across the separate routes. The count measures this construction;
it is not a shortest-path or diameter estimate.

\section{One bridge replacement with a prescribed target shape}
Theorem~\ref{thm:main} constructs a sequence between two given labeled
trees. Consider instead a tree shape $D$ (the donor) and a specified
target shape $S$ on the same number of vertices. Starting with a
graceful labeling of $D$, cut one edge and reconnect the two components
at any pair of vertices giving shape $S$. Allow a fresh bijection of
all vertices to the ranks. Index the new bridge by the position of the
cut edge; every retained edge keeps its own index.

\paragraph{A finite obstruction.}
Let $S$ be the spider with three legs of length two. For every distinct
donor shape that can become $S$ in one bridge replacement, there exists
a graceful labeling for which every such replacement fails to preserve
the indexed edge lengths. Failure persists even if the new length vector
may be obtained from the old one by swapping the unit length with any
one length. This is a permission to permute entries of a length vector
on named edges, whereas a move in Theorem~\ref{thm:main} exchanges edges
on fixed vertex ranks.

The following are witnesses. In the table $ij$ denotes an edge, the
rank string gives the labels of vertices $0,\ldots,6$ in order, and
the last column counts the replacements giving shape $S$.
\[
\begin{array}{lcc}
\text{Donor edges}&\text{Ranks}&\text{Replacements}\\ \hline
01,\ 02,\ 03,\ 04,\ 15,\ 26&0264513&2\\
01,\ 02,\ 03,\ 14,\ 15,\ 26&0364251&2\\
01,\ 02,\ 03,\ 14,\ 25,\ 46&0456321&3\\
01,\ 02,\ 13,\ 24,\ 35,\ 46&1564023&4
\end{array}
\]
For a reproducible exhaustive proof, cut each edge of $S$ and rejoin its
components in every way. Up to isomorphism the distinct shapes other
than $S$ are exactly the four rows. Reverse the enumeration on each
row, retaining all named replacements giving $S$. For each of the
eleven replacements enumerate the $7!$ rank bijections and compare
their length vectors with the six permitted vectors (identity included).
There are zero matches. The script \texttt{verify\_spider.py} performs
these tests. On $S$ with edges $01,02,03,14,25,36$, the same enumeration
realizes every length from one to six on the prescribed edge $36$.
Thus prescribing that edge's length alone cannot explain the failure.
The witnesses leave open the possibility of success from another graceful
labeling of the same donor.

\paragraph{Component length sets: finite evidence.}
Retain the bridge length and the set of internal edge lengths on each
of the two components. Lengths may be reassigned within each component.
Draw a directed arrow $D\to S$ if \emph{every} graceful labeling of $D$
admits at least one such transfer to $S$. The cut, reattachment and new
labeling may depend on the starting labeling. The search in
\texttt{verify\_palettes.py} gives the following closure from the path.
\[
\begin{array}{r|rrrrrrrrrr}
\text{Order}&1&2&3&4&5&6&7&8&9&10\\ \hline
\text{Tree shapes}&1&1&1&2&3&6&11&23&47&106\\
\text{Reached}&1&1&1&2&3&6&11&23&47&106
\end{array}
\]
To reproduce the arrows, generate unrooted shapes by adjoining a leaf
and deduplicating by tree isomorphism. Enumerate all graceful bijections
of each shape. For every oriented cut of a labeled target, index the
bridge length and first component's length set by the two component
shapes rooted at the bridge endpoints. The second length set is the
complement of the first set and the bridge length. For each donor
labeling, query this index over all cuts and all choices of new roots.
Matching rooted shapes identify the two sides up to isomorphism, and
matching length sets certify the transfer. Intersect the supported
targets across all labelings of each donor, then take directed
reachability from the path. Every enumerated shape has a graceful
labeling, so these intersections are nonvacuous. The search uses
target labelings as input to the index. Constructing a suitable
target labeling at arbitrary order remains open.

\section{An ordered color criterion}
The argument works beyond differences. Partition the edges of a graph on
$m+1$ vertices into colors $C_1,\ldots,C_m$. Count isolated vertices as
components. Suppose $C_s$ has at most $s$ components for every $s$, and
for $2\le s<m$ either it has fewer than $s$ or every edge of $C_{s+1}$
joins different components of $C_s$. Then every acyclic choice of one
edge per color above $d$ extends to a rainbow tree. The space of completions
has diameter at most $2^d-1$ if a move can change color one and at most
one other color.

Indeed a single partial forest has $s+1$ components, so some edge of
$C_s$ joins two. For two partial forests differing at one higher color,
their union has at least $s$ components. If no common choice crosses
the union components, every component of $C_s$ lies within one of them.
Equality is forced and the partitions coincide, contradicting the presence
of a color-$(s+1)$ edge in the union. This applies when $2\le s<d$.
Complete color one separately as before. The same induction bounds the
diameter by twice the previous bound plus one, starting at zero. For
differences, the components are residue classes and the next length
crosses them. We do not assert sharpness of the diameter estimate.

\paragraph{Project and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the arguments and verification code. Codex prepared and checked the manuscript. We welcome support from AI laboratories for model access and computing time to extend the proofs and their formal verification.

\smallskip\noindent{\small Manuscript and TeX source licensed under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.}
\begin{thebibliography}{9}
\bibitem{jk} R.~E. Jamison and W.~B. Kinnersley,
\href{https://doi.org/10.1007/s10801-022-01120-7}{Rainbow spanning
trees in abelian groups}, \emph{Journal of Algebraic Combinatorics} (2022).
\bibitem{li} S.~Li,
\href{https://arxiv.org/abs/2610.34877}{Rainbow maps and the number
of graceful labelings of trees}, arXiv:2610.34877 (2026).
\bibitem{my} S.~Maezawa, \emph{Reconfiguration graphs induced by rainbow
spanning trees}, \href{https://www.math.sdu.edu.cn/info/1020/20246.htm}
{Shandong University seminar}, 9 October 2024. Joint work with
Y.~Yamaguchi, as described in the seminar abstract.
\end{thebibliography}
\end{document}